\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Consecutive pair directions]{Consecutive pair directions and maximum hulls\\ of odd polygon animals with $n\ge4k$}
\begin{abstract}
For odd $k\ge1025$ and $n\ge4k$ we give an exact
optimization by a bounded number of minimum cuts of
polynomial size for the convex hull of $n$ edge-connected
regular $k$-gons. It describes all maximizing animals.
Compressing each decreasing step pair gives a list of
single steps and pairs with increasing directions.
The pair directions present form an interval. A missing
level would give a large negative second difference in
the gain from inserting a pair, incompatible with optimality
at the two ends of the gap. At a parity obstruction we
insert two increasing single steps instead.
\end{abstract}
\maketitle

\section{Setting and result}
Take $n$ regular $k$-gons of apothem $1/2$ with disjoint
interiors and connected graph of common whole sides.
 \cite[II.9]{K} asks for the maximum hull area
$M_k(n)$ in cell units and all cases of equality.
Throughout let $k$ be odd and take
\[
 k\ge1025,\; n\ge4k,\; N=n-1,\;
 t=\pi/k,\quad c=\cos(t/2),\quad r=(2\cos t)^{-1}.
\]
Use $e(x)=(\cos x,\sin x)$. A letter $j$ means a centre
step $e(jt)$. We use two kinds of tiles in a word of steps.
A single $j$ has level $j$. A pair $(j+1,j)$ has level
$j+1/2$, vector $2c\,e((j+1/2)t)$ and index $j$.
The tiles are always in order of level, allowing repetitions
of pairs only. Letters at positions $i=0,\ldots,N-1$
must be congruent to $i$ modulo two.

\begin{theorem}\label{main}
Every maximizer up to isometry is a path with a word of
the following form.
\begin{enumerate}
\item At most three initial singles, then positive runs
of pairs at consecutive indices $a,\ldots,b$, with exactly
one single $j$ between the runs at $j-1$ and $j$,
then at most three final singles.
\item The width satisfies $b-a\le k$. Both initial and
final strings of singles, if present, increase by one.
\end{enumerate}
The maximum and all maximizing words are given by the
minimum cut construction in Section~\ref{cuts}. The number
of networks is bounded independently of $n,k$. Each has
polynomial size in $n,k$ with real algebraic capacities.
\end{theorem}

This lowers the large-animal threshold of \cite{Large}
in the stated range of $k$. The method relies on the path
and angle estimates of \cite{Side,Step}. Together with
\cite{Linear} it leaves the intermediate range
$k/64<n<4k$ for such odd $k$ without this type of
optimization. Throughout we count networks and algebraic
operations, with no assertion about a small practical
constant.

\section{Ordered tiles and their exact area}
By \cite{Step}, after an isometry every maximizing word
has first letter zero and
\begin{equation}\label{regular}
 |h_i t-\phi-i\pi/n|\le24t,\qquad h_i\le h_j+1\quad(i<j)
\end{equation}
for some $\phi$. Every descent is by one and two descents
cannot be consecutive. Compress them into pairs. Consecutive
unpaired singles increase strictly. A single before a pair
$(j+1,j)$ is at most $j$ and a single after it at least
$j+1$, since neither boundary is a descent. Two pairs
in order have nondecreasing indices by applying the second
inequality to the first and last letters of the two pairs.
This gives the asserted tile order.

For the next calculation allow any ordered tiles with
correct parities and the first bound in \eqref{regular}
relaxed to $30t$, with no anchor. Let $v_i$ denote the
successive tile vectors, $T=\sum v_i$, and write
$u,v$ for the numbers of singles and pairs. Put
\[
 A=\tfrac k4\tan t,\qquad \delta=r^2\sin t(1-\cos t),
 \quad C=2rc+(-1)^{(k-1)/2}\delta,\quad D=4c h ,
\]
where $h=r$ for $k\equiv1\pmod4$ and $h=1/2$ otherwise.
For odd $n$ use auxiliary angles $\alpha=jt$ with $j$ odd,
$B=2r$ and $\sigma=0$. For even $n$ use
$\alpha=(j+1/2)t$ with integer $j$, $B=2rc$ and
$\sigma=(-1)^j$. Define
\begin{equation}\label{score}
 F_\alpha=2A+\sum_{i<j}\det(v_i,v_j)+Cu+Dv
                   +B\det(T,e(\alpha))+\sigma\delta .
\end{equation}

\begin{lemma}\label{area}
Each such word gives an animal. Twice its hull area equals
$\max_\alpha F_\alpha$. The initial cell has a normal at zero.
\end{lemma}
\begin{proof}
The separation estimate of \cite{Step} still holds since
$l(2/\pi-30t)>\sec t$ for $l\ge2$. The alternating
grids fit the cells. The direction of $T$ differs from
$\phi+(N-1)\pi/(2n)$ by at most $\arcsin(30t/(2/\pi))<0.15$.
Thus the closing side and the ordered tile vectors form a
convex polygon. In detail the first and last tile directions
are within $0.1$ of $\phi$ and $\phi+\pi$ respectively.
The closing turns are between zero and $\pi$, and the ordered
directions make one circuit.

We check the supporting cells. At a single step the
translated supports agree exactly at the two perpendicular
normals, since both are halfway between successive vertex
grids. Their difference has the sign of the centre projection
difference elsewhere. Indeed outside angular distance $t$
of the two zeros the centre difference dominates
$r-1/2$, and inside, its derivative in magnitude is at
least $\cos t$ while centred support derivatives together
are bounded by $\tan t$ almost everywhere. For a pair
the endpoint cells have identical orientation, so the
same sign rule holds for the tile vector.

The intermediate cell of a pair cannot contribute.
To beat both neighbours its normal must lie within $t/2$
of the left normal of the pair vector, by the two single
step comparisons. If the intermediate centre is $P_l$,
take the longer of the subpaths to $P_0,P_N$, of length
$L\ge N/2$. In the ideal regular list the displacement
towards that end projects on the local left normal by at
least
\[
          (2/\pi)L\sin(L\pi/(2n)).
\]
Here the ideal local direction is $\phi+(l-1/2)\pi/n$,
so the ideal average step direction on that subpath differs
by $L\pi/(2n)$, with traversal reversed on the initial
subpath. Errors in the steps and normal together cost
at most $61t L$. The difference still exceeds $r-1/2$.

For the retained cells the successive support differences
therefore have the signs of the projections of the tile
vectors. In the closed convex polygon these signs have
one positive and one negative interval cyclically, ignoring
zeros. The closing comparison may change sign only within
$t$ of a normal to the chord. If it does, the first and
last tile projections have opposite signs there, since
the closing turns are within $0.3$ of $\pi/2$. Either
sign thus retains the single interval property. The
supporting cell follows the polygon in order, switching
on the right normals of the tiles and at the outward
closing switch. For collinear runs one can include every
intermediate contact with a zero angle interval.

Apply the bridge formula of
\cite[Section 4]{Many}. For precision, with contact radii
$x,y$ at a transition along $v_i$, and signed radius jump
$\gamma$, the shoelace contribution in addition to twice
centre area and the overall $2A$ is
\[
 \det(x+y,v_i)+r^2\left(\sin\gamma-
                       \frac{\gamma}{2t}\sin(2t)\right).
\]
This follows by telescoping the centre terms along cell
arcs and using total angle $2\pi$ including jumps.
A single gives $C$. At a pair the outward normal index
is $j+(1-k)/2$ and the departure cell has normal parity
$j+1$. The common support is $h$. Choose identical radii
at the two ends, giving $D$, also at a tie.

At the closing side use the comparison in \cite{Many}.
For odd $n$ the nearest allowed vertex angle to the outward
normal maximizes the closing contribution. For even $n$
the candidate midpoint scores are $B\det(T,e(\alpha))+
\sigma\delta$. Their consecutive difference at boundary
$jt$ is $-2r\sin t$ times the translated support difference
there, as in that calculation. Only the nearest midpoint
of each parity needs to be tested, within $t$ of the
normal modulo $2\pi$. The support difference is strictly
increasing there and selects the interval containing
the switch. This proves \eqref{score} with the stated
maximization.
\end{proof}

\section{The gain from moving a pair}
Fix a maximizing word obeying \eqref{regular} and one
maximizing $\alpha$. Index each tile by its real level $x$,
with length $l_x$ equal to one or $2c$, counting repetitions
separately. For a prospective pair at index $j$ put
$z=(j+1/2)t$ and
\[
 U_j=2c\left(\sum_x l_x\sin|xt-z|+B\sin(\alpha-z)\right).
\]
This is the interaction of an inserted pair with all
existing tiles in sorted order and with the closing term.
Here $\sin|u|$ means the sine of the absolute argument,
which can be negative when the span exceeds $\pi$.

\begin{lemma}\label{potential}
Between the first and last occupied pair indices, inclusive,
$U_j\ge1.1n$. At an unoccupied index strictly between them,
\[
                      U_{j-1}+U_{j+1}-2U_j<-9t.
\]
\end{lemma}
\begin{proof}
A pair contribution to the inner sum equals the sum of
the two letter contributions $\sin|h_i t-z|$ unless its
own index is $j$. In that case the sum over letters
overcounts by $2\sin(t/2)$ per pair. We can avoid this
error by replacing both letters by the midpoint angle and
weighting each by $c$. Their midpoint errors against the
ideal list are at most $24t+\pi/(2n)$. Consequently the
loss per letter compared to the ideal list is at most
$24.2t$, including $1-c$.

The integral mean of $\sin|\phi+u-z|$ on $[0,\pi]$
is at least $(2/\pi)\cos(24t)>0.6348$, since $z$
lies between $\phi-24t$ and $\phi+\pi+24t$.
The left sum on the regular mesh has error at most $\pi$
in the unnormalized sum by the Lipschitz bound. Omit its
last term and allow the closing term to cost $1.01$.
We obtain
\[
 U_j\ge2c(0.634n-\pi-24nt-2.01)>1.1n.
\]

Apply the operator $U_{j-1}+U_{j+1}-2\cos t\,U_j$.
The closing term and all tile terms with no interior
change of sign in the absolute argument vanish. At an
unoccupied level only the singles $j,j+1$ can remain,
each contributing $2c(2\sin(t/2))=2\sin t$. Indeed
$\sin(3t/2)+(1-2\cos t)\sin(t/2)=2\sin(t/2)$.
The ordinary second difference is therefore at most
\[
      4\sin t-2(1-\cos t)U_j
                    \le4t-0.99t^2(1.1n)<-9t
\]
by $nt\ge4\pi$.
\end{proof}

\begin{lemma}\label{interval}
The occupied pair indices form a nonempty interval.
\end{lemma}
\begin{proof}
If there are no pairs, all letters increase strictly,
contradicting $N-1\le (N-1)k/n+48$ from \eqref{regular}.
Suppose consecutive occupied indices $p<q$ have $q-p>1$.
Remove one pair at $p$ and insert at $j=p+1$.
After the single of level $j$, if present, and before
the single of level $j+1$, if present, consider the
parity of the next position. If it is $j+1$ modulo two,
insert $(j+1,j)$. Otherwise neither of the two singles
was present, since either would force this parity.
Insert the two singles $j,j+1$ in increasing order.
The latter choice has the same total vector and changes
the internal and bridge contributions by
\[
                     \sin t+2C-D\ge0 .
\]
Indeed $C\ge1$ by $1-\cos t=2\sin^2(t/2)$ and the bound
on $\delta$, while $D\le2\sec t\le2+\sin t$.

All old letters move by at most two positions. The new
letters differ from the removed ones by at most two
indices. Between the old and new positions there are at
most two singles, since the levels are consecutive and
the new pair level was vacant. Thus the relaxed $30t$
window in Lemma~\ref{area} holds, with the same $\phi$,
also if the first letter changes. Evaluating at the old
$\alpha$ gives a lower bound for the new doubled area.
The gain is at least
\[
            U_{p+1}-U_p-4c^2\sin t ,
\]
where the last term removes the interaction with the
deleted pair. Thus $U_{p+1}-U_p\le4t$.
Moving from $q$ to $q-1$ similarly gives
$U_q-U_{q-1}\ge-4t$. These inequalities contradict
Lemma~\ref{potential}, since the successive differences
decrease by more than $9t$ at each vacancy.
\end{proof}

\section{The two ends}
Between pairs at consecutive indices $j-1,j$ there can
be only the single $j$, and it must occur to change
parity. The nearest-direction lemma of \cite{Step}
gives a nondecreasing sequence of directions of span
strictly below $\pi$ within $t$ of the step angles.
Thus the difference from a letter $a$ in the first
pair to a later letter $b+1$ in the last pair is less
than $(k+2)t$, giving $b-a\le k$ when $a<b$.

We give details bounding consecutive singles. For a
single, the direction in that lemma is the angle of the
ray from the midpoint of the closing bridge to the
midpoint of the single's bridge, plus $\pi/2$.
Indeed these are the actual transitions by
Lemma~\ref{area}, since the adjacent tile directions
are distinct at a single and the switch there is at
a unique contact radius on each side. Each ray segment
has length at least $0.27n$. To verify this, replace
bridge midpoints by midpoints of the corresponding
centre segments at cost at most $2r$. Replace the steps
by the ideal list. For the vector from closing midpoint
to step midpoint the coefficients on the steps are
$\pm1/2$ or zero, so the cost is at most $12nt$.
The ideal path lies on a circle of radius
$1/(2\sin(\pi/(2n)))$. The ideal closing midpoint is
at distance $1/2$ from its centre, and a step midpoint
at distance $\tfrac12\cot(\pi/(2n))$. Hence the lower
bound follows from $n\ge4100$.

Consecutive single bridge midpoints are at distance
at most $1.01$ if their letters differ by one. To avoid
assuming that fact, first bound the distance by $1+2r$
using the centre segments. The ray angle difference is
then at most $2\arcsin((1+2r)/(0.54n))<t$.
The letter difference is a positive odd integer below
three and so equals one. Now the contact radii at
the two transitions differ in angle by at most $3t$.
The improved distance bound $1.01$ follows, giving
an angle difference at most $2\arcsin(1.01/(0.54n))<t/3$.
Four successive singles would have to span at least
$3t-2t=t$ in ray angle, a contradiction.

\section{Optimization by minimum cuts}\label{cuts}
Normalize the first letter to zero. Enumerate the two end
lengths from zero through three. The initial singles are
determined. The first pair index $a$ is within $55$ of
zero and the last $b$ within $55$ of $k$, by
\eqref{regular}, $|\phi|\le24t$ and $k/n\le1/4$.
Similarly all final singles are within $55$ of $k$.
Enumerate these integers and retain only the order,
width and parity patterns of Theorem~\ref{main}. The
parities do not depend on positive run counts $p_j$
because every pair consumes two steps. Check the first
letter and require $\sum_{j=a}^b p_j$ to equal half
the remaining number of steps after singles are removed.

Enumerate a phase $\phi'$ on the $t$ mesh with
$|\phi'|\le25t$. Require
\begin{equation}\label{box}
          |h_i t-\phi'-i\pi/n|\le25t
\end{equation}
throughout. Rounding the true phase includes every
maximizer. Conversely every retained word is feasible by
Lemma~\ref{area}. Enumerate the closing labels of the
appropriate type within $70t$ of $\pi$.
This suffices because the total direction differs from
the middle ideal direction by at most
$\arcsin(25t/(2/\pi))$. The window
covers the phase, the shift $\\pi/n$ and the additional
mesh unit to a maximizing label.

For fixed choices let $Z_j=\sum_{l=a}^j p_l$ with
$Z_{a-1}=0$ and $Z_b$ fixed. The position of each
singleton depends affinely on a single prefix.
For each of the two letter types of a run, test only
its first and last position since the index increases
and the letter stays constant. The former depends only
on $Z_{j-1}$ and the latter only on $Z_j$. Thus
\eqref{box} gives individual integer bounds on prefixes.
The remaining constraints are $Z_j\ge Z_{j-1}+1$.

The only quadratic terms of \eqref{score} are
\[
       4c^2\sum_{a\le i<j\le b}p_i p_j\sin((j-i)t).
\]
In the free prefixes the mixed coefficient at $i<j$,
with $x=(j-i)t$, is
\[
 4c^2(2\sin x-\sin(x+t)-\sin(x-t))
             =8c^2(1-\cos t)\sin x\ge0
\]
by the width bound. This includes adjacent indices.
Represent a prefix by threshold bits $[Z_i\ge h]$ for
$1\le h\le N$. Use implications for nesting and the
one-unit increments, with fixed truth values outside
the bounds. Discard inconsistent systems by interval
propagation. Expand each unary term by differences.
In the negative objective each mixed product $-Cxy$
on two bits with $C\ge0$ is $Cx(1-y)-Cx$, realized
by an arc and a unary term. Unary terms are terminal
arcs up to constants. Use a capacity exceeding the sum
of finite capacities for hard implications. This gives
$O(kn)$ vertices and $O(k^2 n^2)$ arcs. All weights are
algebraic since all directions are rational multiples
of $\pi$.

Take the largest score obtained after restoring the
constants, and divide by $2A$ for $M_k(n)$. All words
from the attaining minimum cuts, with duplicates and
isometric copies identified if desired, give precisely
the maximizers. This completes the proof.

The Lean file \texttt{Item21Tiles.lean} checks the
trigonometric recurrence, scalar curvature and gap
contradiction, integer bounds and prefix coefficient.
The geometric reduction and network construction remain
written proofs.

\end{document}